\documentclass[11pt,letterpaper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,microtype}
\usepackage[margin=1.04in,headheight=14pt]{geometry}
\usepackage{xcolor}
\definecolor{link}{HTML}{125D62}
\usepackage[colorlinks=true,allcolors=link,bookmarksnumbered=true]{hyperref}
\hypersetup{pdftitle={Signs across maximal Taylor gaps in Williamson's problem},
 pdfauthor={Justin Bronder}}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newcommand{\R}{\mathbb R}

\newcommand{\dd}{\mathrm d}
\newcommand{\sgn}{\operatorname{sgn}}
\newcommand{\e}{\mathrm e}
\newcommand{\pin}{c206ca734c2e6b033fb8d65f849038c861006388}
\title{\vspace{-2.3em}Signs across maximal Taylor gaps\\in Williamson's problem}
\author{Justin Bronder\\[-1pt]
\small\href{https://orcid.org/0009-0006-0452-8314}{ORCID 0009-0006-0452-8314}}
\date{\small December 24, 2026}
\begin{document}
\maketitle
\begin{abstract}
Let $f(z)=\sum_{j\ge0}a_jz^j$ be a real entire function in the class $V_{2p}$ of Williamson's problem. If $a_m\ne0$ and the next $2p+1$ coefficients vanish, we prove that $a_m a_{m+2p+2}<0$ unless $f$ is a polynomial of degree $m$. This sign rule strengthens the sharp gap bound proved by Dominik Opwis. We give a variational proof of the underlying power-sum inequality. At an interior maximum, a derivative forces a common root that can be cancelled. A complex inverse function excludes the remaining endpoint configurations. Varying the last power sum gives the sign rule.
\end{abstract}

\section{The sign at the end of a gap}

Suppose the first five Taylor coefficients are $1,-2,0,0,0$. For an arbitrary entire function these data say nothing about the sixth coefficient. In the class $V_2$ defined below, the sixth coefficient must be positive unless the function is $1-2z$.

For an integer $p\ge0$, put $q=2p+2$. Following Hayman and Lingham \cite[Problem 2.74]{HL}, let $V_{2p}$ consist of functions
\[
 f(z)=g(z)\exp(-az^q),\qquad a\ge0,
\]
where $g$ is a constant multiple of a real entire function of genus at most $q-1$ with only real zeros. We call a function real if it takes real values on the real axis. Williamson asked whether a nonpolynomial with $f(0)=1$ in $U_{2p}=V_{2p}\setminus V_{2p-2}$ can have $q$ consecutive zero coefficients, with $U_0=V_0$. Opwis \cite{Opwis} proved that it cannot, even in $V_{2p}$. We consider what happens with one fewer zero.

\begin{theorem}\label{thm:gap}
Let $f(z)=\sum_{j\ge0}a_jz^j$ be real and in $V_{2p}$. If $m\ge0$, $a_m\ne0$ and
\[
 a_{m+1}=\cdots=a_{m+q-1}=0,
\]
then either $f$ is a polynomial of degree $m$ or $a_m a_{m+q}<0$.
\end{theorem}

Thus a nonpolynomial has at most $q-1$ consecutive zero coefficients after its first nonzero term. The qualification matters, since multiplying by a power of $z$ can introduce arbitrarily many initial zeros. The function $\exp(-z^q)$ attains the bound repeatedly.

For $p=0$ the sign follows from the classical Laguerre inequality. Indeed, $h=f^{(m)}$ belongs to the Laguerre--P\'olya class, $h(0)\ne0$ and $h'(0)=0$. Thus
$-h(0)h''(0)\ge0$, and the equality case forces $h$ to be a constant times a real exponential \cite[Theorem 2.1 and the following remark]{CE}. Since $h'(0)=0$, this makes $h$ constant.
Another classical special case is $f=Q\e^{bz}$, where $Q$ is a real-rooted polynomial with $Q(0)=1$ and $b$ is real and nonzero. For a polynomial $S$ of degree $m$, agreement of $S/Q$ with $\e^{bz}$ through degree $m+2$ would force two consecutive zero coefficients of $f$ after $S$. The order bound $m+1$ for such approximations is due to N{\o}rsett and Wolfbrandt \cite{NW}. See also \cite[Theorem 8]{WHN}.

Opwis's proof uses power sums and, for nonreal roots of a Taylor section, counts regions in the upper half-plane. We use the same reduction to power sums. Our argument varies one real entry while moving the coefficients of a polynomial to preserve the matching conditions. The polynomial that controls the discrepancy also controls its derivative. We first state the two comparisons we need and show how the second gives Theorem~\ref{thm:gap}.

\section{Two power-sum comparisons}

Let $q\ge2$ be even. Let $u=(u_i)$ be a finite or countably infinite list of nonzero real numbers with $\sum_i|u_i|^q<\infty$. Let
\[
 T(x)=x^m+c_1x^{m-1}+\cdots+c_m
\]
be a real monic polynomial with $T(0)\ne0$. Its roots $w_1,\ldots,w_m$ may be complex and are listed with multiplicity. Allow $m=0$, in which case $T=1$. Write
\[
 s_j=\sum_i u_i^j\quad(j\ge q),\qquad
 p_j=\sum_{\ell=1}^m w_\ell^j\quad(j\ge1),\qquad
 D=p_q-s_q,\quad L=q+m .
\]
All power sums used below are real. Equality of lists means equality as multisets.

\begin{theorem}[Full matching]\label{thm:full}
If $p_j=s_j$ for $q<j\le L$, then $D\le0$, with equality exactly when $u=w$.
\end{theorem}

\begin{theorem}[One fewer match]\label{thm:sign}
Let $m\ge1$. If $p_j=s_j$ for $q<j<L$ and $D\ge0$, then either $u=w$ or
\begin{equation}\label{eq:sign}
 T(0)(p_L-s_L)<0 .
\end{equation}
\end{theorem}

\begin{proof}[Proof of Theorem~\ref{thm:gap} from Theorem~\ref{thm:sign}]
If the first nonzero Taylor term is $a_kz^k$, replace $f$ by $f/(a_kz^k)$ and shift the indices by $k$. This preserves the class and the sign of the product in the conclusion. We may therefore take $f(0)=1$.

Let $u_i$ be the reciprocals of the zeros of $f$, with multiplicity. The genus bound gives $\sum_i |u_i|^q<\infty$. Near the origin, with the logarithm zero there,
\begin{equation}\label{eq:log}
 \log f(z)=R(z)-az^q-\sum_{j\ge q}s_j z^j/j,\qquad \deg R<q.
\end{equation}
Indeed, if the canonical product uses primary factors of genus $h<q-1$, replacing them by factors of genus $q-1$ changes the exponent by a polynomial of degree at most $q-1$, since $\sum_i|u_i|^{h+1}<\infty$. The logarithms of the new factors converge normally near zero by the bound $O(|u_i z|^q)$.

For $m=0$ we have $a_q=-a-s_q/q$ by \eqref{eq:log} and the assumed gap. Equality to zero forces $a=0$, no zeros of $f$, and $R=0$ by the lower coefficients. Hence $f=1$.

For $m\ge1$ put
\[
 S(z)=\sum_{j=0}^m a_j z^j,\qquad T(x)=x^m S(1/x).
\]
Then $T(0)=a_m$, $S(z)=\prod_\ell(1-w_\ell z)$ and $\log S(z)=-\sum_{j\ge1}p_jz^j/j$ near zero. Since $f-S=a_Lz^L+O(z^{L+1})$ and $S(0)=1$, the difference $\log f-\log S$ has the same expansion to order $L$. Comparing coefficients gives
\[
 D=qa\ge0,\qquad p_j=s_j\quad(q<j<L),\qquad p_L-s_L=L a_L .
\]
Now \eqref{eq:sign} gives the desired sign. If $u=w$, then $a=0$ and all terms of degree at least $q$ in the two logarithms agree. The lower coefficients already agree, so $f=S$.
\end{proof}

\section{A variation that cancels an entry}

Under full matching, summing $w_\ell^q T(w_\ell)=0$ and cancelling matched powers yields
\begin{equation}\label{eq:sum}
 D=-\sum_i u_i^q\,\frac{T(u_i)}{T(0)} .
\end{equation}
Individual terms need not be nonpositive. For $q=4$, take $u=(1,-1/2)$ and $T(x)=x-w$ with $w=(31/32)^{1/5}$. The fifth powers match. The term from $1$ is positive, yet $D=w^4-17/16<0$. We will use $T$ to recognize a stationary point of the whole sum.

\begin{lemma}\label{lem:compact}
For fixed $q$ and $m\ge1$, bounded values of $p_{q+1},\ldots,p_L$ imply bounded roots, even if zero roots are allowed. The map
\[
 (c_1,\ldots,c_m)\longmapsto (p_{q+1},\ldots,p_L)
\]
has an invertible derivative wherever $T(0)\ne0$, including at repeated roots.
\end{lemma}
\begin{proof}
If the largest root modulus tends to infinity, divide all roots by that modulus and pass to a convergent subsequence. The limiting list contains a root of modulus one but has all $m$ indicated power sums zero. For its distinct nonzero values $v_1,\ldots,v_d$ with multiplicities $n_k$, the first $d$ equations are
\[
 \sum_{k=1}^d (n_k v_k^{q+1})v_k^j=0,\qquad 0\le j<d.
\]
The Vandermonde matrix is invertible, a contradiction.

For the derivative, put $S(z)=z^mT(1/z)=1+c_1z+\cdots+c_mz^m$. The power sums are polynomials in the coefficients by Newton's identities. Differentiating the formal identity $\log S(z)=-\sum_{j\ge1}p_jz^j/j$ with respect to the coefficients gives
\begin{equation}\label{eq:series}
 S(z)\sum_{j\ge1} \frac{\dd p_j}{j}z^j=-\dd S(z).
\end{equation}
Suppose a coefficient variation has $\dd p_j=0$ for $q<j\le L$. On the right the degree is at most $m$. Comparing the coefficients of $z^{m+k}$ for $k=q,q-1,\ldots,1$ in turn gives $c_m\,\dd p_k/k=0$ at each step. Since $c_m=T(0)\ne0$, all these differentials vanish. Equation~\eqref{eq:series} now gives $\dd S=0$ by comparison through degree $m$. Thus the derivative is injective and hence invertible.
\end{proof}

The same coefficient comparison at degree $m+q$, now for an arbitrary variation, gives
\begin{equation}\label{eq:diff}
 \frac{\dd p_q}{q}=\sum_{j=1}^m b_j\frac{\dd p_{q+j}}{q+j},
 \qquad
 1-\frac{T(x)}{T(0)}=\sum_{j=1}^m b_jx^j .
\end{equation}
Indeed $b_j=-c_{m-j}/c_m$, with $c_0=1$. Both calculations apply unchanged at multiple roots.

Suppose the full matches hold. Vary one real entry $u_i=t$ and fix the others. By Lemma~\ref{lem:compact} the coefficients vary locally to keep every match, even if individual roots cannot be followed differentiably. Substituting $\dd p_{q+j}=(q+j)t^{q+j-1}\dd t$ into \eqref{eq:diff} gives
\begin{equation}\label{eq:slope}
 \boxed{\displaystyle \frac{\dd D}{\dd t}=-q\,t^{q-1}\frac{T(t)}{T(0)}.}
\end{equation}
Thus at an interior maximum a nonzero entry must also be a root of $T$. Cancelling it once from each list leaves $D$ unchanged and preserves all matches needed at the smaller degree.

\section{Full matching}

\subsection{Reduction to the endpoints}

We first prove $D\le0$ for finite lists. Suppose otherwise and choose a counterexample with $n+m$ minimal, where $n$ is the length of $u$. If $m=0$, then $D=-s_q\le0$ by parity. If $n=0$, the Vandermonde argument in Lemma~\ref{lem:compact} excludes any nonzero roots. Thus $n,m>0$.

Scale both lists by the same positive factor so that all entries of $u$ belong to $[-1,1]$. This preserves the matches and the sign of $D$. Maximize $D$ over all matching pairs of these sizes with $u\in[-1,1]^n$, allowing zero entries and zero roots. The feasible set in entry and coefficient coordinates is closed and bounded by Lemma~\ref{lem:compact}, hence compact. Its maximum is positive.

No entry or root vanishes at the maximum, since deleting zeros leaves the initial block of matches needed for the smaller problem. There is no common entry, by cancellation and minimality. Formula~\eqref{eq:slope} now excludes every interior entry. Write $r,s$ for the multiplicities of $1,-1$ respectively.

\subsection{An impossible inverse}

Put $S(z)=z^m T(1/z)$ and define
\[
 Q(z)=(1-z)^r(1+z)^s,\qquad
 P(z)=\sum_{j=1}^q(s_j-p_j)z^j/j,\qquad
 F(z)=\frac{S(z)\e^{-P(z)}}{Q(z)} .
\]
Here $s_j=r+(-1)^j s$ is defined also for $j<q$. Since $Q$ is the reversed product for the first list, matching gives $\log F(z)=O(z^{L+1})$ at zero. Differentiation yields
\begin{align*}
 F'(z)&=\frac{N(z)\e^{-P(z)}}{Q(z)(1-z^2)},\\
 N(z)&=(1-z^2)(S'(z)-S(z)P'(z))
       +\bigl(r(1+z)-s(1-z)\bigr)S(z).
\end{align*}
The polynomial $N$ vanishes to order at least $L$ at zero. Its highest-degree term is $-DT(0)z^{L+1}$, since $P$ has leading term $-Dz^q/q$. Consequently
\begin{equation}\label{eq:N}
 N(z)=-DT(0)z^L(z-c),\qquad c\in\R .
\end{equation}
Reflecting both lists replaces $F(z)$ by $F(-z)$ and $c$ by $-c$. We may assume $c\le0$. Then $2rS(1)=-DT(0)(1-c)\ne0$, so $r>0$ and $1$ is a pole. If $s>0$, we have $S(-1)\ne0$ by the absence of common entries. If $s=0$, the factor $1+z$ in the derivative cancels. Thus all finite critical values of $F$ are real.

On $(1,\infty)$ the derivative never vanishes. At $1^+$ the limit is infinite with sign $(-1)^{r+1}\sgn T(0)$ by \eqref{eq:N}. At $+\infty$ the limit is infinite with sign $(-1)^r\sgn T(0)$, since $-P(x)\to+\infty$. Hence the restriction has a real analytic inverse on the entire real line. Let $h$ be its holomorphic germ at the value zero.

\paragraph{No finite nonzero asymptotic value.}
Suppose $F(z)\to b\ne0$ along a continuous curve with $|z|\to\infty$. We have
\[
 \frac{S(z)}{Q(z)}\sim(-1)^r T(0)z^{m-r-s}.
\]
Taking absolute values gives $\Re P(z)=O(\log |z|)$. Dividing by $|z|^q$ shows that $\cos(q\arg z)\to0$. A connected tail of the curve must therefore lie in one of finitely many disjoint narrow sectors about the corresponding rays. On that sector near infinity $S/Q$ has a logarithm with bounded imaginary part. Also $F$ has a bounded logarithm along the tail, using a disk about $b$ avoiding zero. The difference
\[
 \log(S/Q)-P-\log F
\]
is a fixed multiple of $2\pi i$ there, so $\Im P$ is bounded. This contradicts $|P(z)|\sim D|z|^q/q$.

\paragraph{Continuation of the inverse.}
On the Taylor disk of $h$ the identity
\[
 S(h(y))\exp(-P(h(y)))=yQ(h(y))
\]
excludes every pole of $F$ from the image, and $F(h(y))=y$. If the Taylor radius is finite, some boundary point $b$ admits no holomorphic extension. It cannot be real. On the real diameter, $h$ agrees by uniqueness with the real inverse. Each real endpoint $y$ of the diameter has a preimage $x>1$ with $F'(x)\ne0$, so this inverse extends holomorphically near $y$.

If $h(tb)$ has a bounded subsequence as $t\uparrow1$, take a subsequential limit $z_*$. The same identity excludes poles, so $F(z_*)=b$. Since $b$ is nonreal, $F'(z_*)\ne0$. A local inverse at $b$ taking $b$ to $z_*$ agrees with $h$ near a sufficiently late subsequence point by local uniqueness. It then agrees on the entire connected overlap of the two disks. This extends $h$ across $b$. In the remaining case $|h(tb)|\to\infty$, and $F(h(tb))=tb\to b$ gives the excluded asymptotic value.

Thus $h$ is entire. The identity $h(F(x))=x$ for $x>1$ extends to the plane minus the poles of $F$. Since $F(0)=1$, differentiating at zero gives $h'(1)F'(0)=1$, whereas \eqref{eq:N} gives $F'(0)=0$. This rules out the positive maximum.

\subsection{Infinite lists and equality}

For $m>0$, truncate an infinite list $u$. Its matched sums converge to those of $T$. By the local inverse in Lemma~\ref{lem:compact}, for each sufficiently long truncation there is a real monic polynomial close to $T$ matching the truncated sums, and these polynomials converge to $T$. The finite inequality passes to the limit. For $m=0$ it is immediate.

At equality, varying any one entry gives a local maximum. If $m>0$, formula~\eqref{eq:slope} makes every entry a root of $T$. Infinitely many entries from a finite set of nonzero values would contradict summability. There are at most $m$ distinct values in the union of the two finite lists. Applying the Vandermonde argument to the differences of their multiplicities gives $u=w$. For $m=0$, equality forces the list to be empty. The converse is immediate. This proves Theorem~\ref{thm:full}.

\section{Varying the last power sum}

\begin{proof}[Proof of Theorem~\ref{thm:sign}]
If $p_L=s_L$, Theorem~\ref{thm:full} gives $D=0$ and $u=w$. Suppose instead that $T(0)(p_L-s_L)>0$. Keep the list $u$ fixed. Set
\[
 \sigma=\sgn T(0),\qquad B=|p_L-s_L| .
\]
For a variable real monic polynomial $A$ of degree $m$, write $p_j(A)$ for the sum of the $j$th powers of its roots and $D(A)=p_q(A)-s_q$. Impose
\[
 p_j(A)=s_j\quad(q<j<L),\qquad \sigma A(0)\ge0,\qquad
 0\le\sigma\bigl(p_L(A)-s_L\bigr)\le B .
\]
This set contains $T$ and is compact by Lemma~\ref{lem:compact}. Wherever $A(0)\ne0$, we can use $p_L(A)$ as a local coordinate with the preceding matches fixed. Since $b_m=-1/A(0)$, equation~\eqref{eq:diff} gives
\[
 \frac{\dd D}{\dd p_L}=-\frac{q}{L A(0)} .
\]
At $T$, moving $p_L$ slightly toward $s_L$ increases $D$. Thus the maximum of $D(A)$ on the compact set is strictly positive.

At a maximizer, $p_L(A)=s_L$ is impossible by Theorem~\ref{thm:full} if $A(0)\ne0$. If $A(0)=0$, discard all zero roots. The remaining degree is at most $m-1$, so the fixed matches alone suffice for Theorem~\ref{thm:full}, again excluding a positive maximum. At every remaining point the local move toward $s_L$ still increases $D$. This is a contradiction.
\end{proof}

\section{Positive lists and the role of the hypotheses}

\begin{corollary}
For positive $u_i$, both power-sum theorems hold for every integer $q\ge1$, with the other hypotheses unchanged.
\end{corollary}
\begin{proof}
Apply the theorems at exponent $2q$ to the list of pairs $\pm\sqrt{u_i}$ and the polynomial $T(x^2)$. The odd power sums on both sides vanish. At order $2j$ the respective sums are $2s_j$ and $2p_j$, and the summability condition is preserved. The constant term is unchanged. Squaring every member of a paired multiset recovers each original entry with twice its multiplicity. Thus equality descends as well.
\end{proof}

Mixed signs matter for odd $q$. For $u=(1,-1)$ and the single root $w=2^{1/(q+1)}$, the sums at $q+1$ agree but $D>0$.
Integer multiplicities also matter. At $q=m=2$ give the single entry $1$ weight $\lambda=6561/4913$ in each sum. The roots $18/17,9/17$ satisfy $p_3=p_4=\lambda$ but $p_2-\lambda=324/4913>0$.

\section*{Contributions and verification}
The author directed the investigation, supplied the initial manuscript and arranged the reviews. OpenAI Codex developed the variation, cancellation and inverse function argument and drafted the text. In a review of the earlier proof, Claude Opus 5.6 identified the need to exclude initial zeros and proposed the sign theorem, the simultaneous maximization over a cube and the positive-list extension. The follow-up with Codex gave the compact maximization proof of the sign comparison and the paired square-root reduction. Claude Opus 5.6 reviewed the integrated argument. A local Qwen model also checked an earlier draft. Opwis's Lean formalization concerns his proof of the gap bound. The arguments given here have not been formalized.

\end{document}